\documentclass[11pt,letterpaper]{article}
\usepackage[textwidth=6.32in,textheight=8.94in,headheight=15pt,headsep=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,array,enumitem,fancyhdr,xcolor}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{RGB}{25,54,82}
\definecolor{pine}{RGB}{12,91,84}
\usepackage[colorlinks,linkcolor=ink,citecolor=pine,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Sharp Equitable DP-Coloring Thresholds},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Equitable and strongly equitable correspondence coloring},
  pdfkeywords={DP-coloring, equitable coloring, correspondence coloring, strong equity, token graphs, 05C15}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ginj}{g_{\mathrm{inj}}}
\newcommand{\gse}{g_{\mathrm{se}}}
\newcommand{\setm}{\smallsetminus}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\R}{\mathbb R}
\newcommand{\lk}{\operatorname{link}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\slots}{\operatorname{slots}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textup{doi:}\nolinkurl{#1}}}
\setlist[enumerate]{leftmargin=*,itemsep=.22em,topsep=.35em,parsep=0pt}
\allowdisplaybreaks[1]

\title{\bfseries Sharp Equitable DP-Coloring Thresholds}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 14, 2026}

\begin{document}
\maketitle
\begin{abstract}
In a DP-coloring, edge matchings forbid pairs of local choices, while
equity counts occurrences of the same color name throughout the graph.
Write \(n=(s-1)k+t\) with \(1\le t\le k\). For every \(D\ge1\) and \(k\ge2D+1\),
each \(k\)-cover of an \(n\)-vertex graph of maximum degree at most
\(D\) admits a DP-coloring in which every name occurs at most \(s\)
times and at most \(t\) names occur \(s\) times. The bound is sharp
even for \(k=n\). Thus the injective, equitable and strongly equitable
DP-coloring thresholds all equal \(2D+1\).
We bound a weighted Hodge Laplacian using exchanges of vacant vertices.
When names can repeat, we fill chains alternating under permutations
of copies of each name and use a second chain complex to control the
unused copies. Already at \(D=4\) and \(k=9\), a balanced coloring
outside a chosen block can prevent every injective extension.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose \(n\) vertices each have a list of \(n\) names. Adjacent
vertices must avoid certain pairs of names, with each choice at one
end ruling out at most one choice at the other. Can the vertices all
take different names? Kierstead, Kostochka and Xiang~\cite[\S6,
item~3]{KKX} asked this when every degree is less than \(n/2\).
We give an affirmative answer. The same degree bound in terms of the
list size also determines how evenly the names can be used when there
are more vertices than choices per list.

\subsection{Covers and quotas}

All graphs are finite and simple. A \(k\)-\emph{cover} of \(G\)
assigns a set \(L(v)\) of \(k\) distinct color names to each vertex
\(v\) and a matching between the local copies of \(L(v)\) and \(L(w)\)
to each edge \(vw\). Matchings may be partial or empty. A
\emph{DP-coloring} chooses a name from each list and avoids every
matched pair. This is correspondence coloring in the sense of
Dvo\v r\'ak and Postle~\cite{DP}. A cover is \emph{plain} if all
lists are identical. Its matchings may still vary from edge to edge.

The \emph{load} of a name is the number of vertices receiving it.
Names have global identities, even when a matching pairs different
names. For \(n=|V(G)|\ge1\) write
\[
         n=(s-1)k+t,\qquad 1\le t\le k,\qquad s=\lceil n/k\rceil .
\]
Following~\cite{KKX}, a coloring is \emph{equitable} if every load
is at most \(s\). A name of load \(s\) is \emph{full}. The coloring
is \emph{strongly equitable} if it is equitable and at most \(t\)
names are full. For example, on four vertices with three choices
per list, loads \(2,2\) satisfy the cap but violate the second quota.
When \(k\mid n\), the second quota follows by summation. For \(n\le k\)
both forms of equity amount to injectivity.

For \(D\ge0\), let \(g(D)\) be the least positive integer \(k_0\)
such that for every \(k\ge k_0\), every \(k\)-cover of every graph
of maximum degree at most \(D\) admits an equitable DP-coloring.
Define \(\gse(D)\) by requiring strong equity. Define \(\ginj(D)\)
by requiring injectivity and restricting the graphs at each \(k\)
to those of order \(n=k\).

\subsection{The three thresholds}

Kierstead, Kostochka and Xiang~\cite[Theorem~13 and \S6, item~2]{KKX}
proved \(\gse(D)\le3D^2\) for \(D\ge1\) and asked whether the
equitable and strongly equitable thresholds grow linearly. Peng and
Wu~\cite[Theorem~1]{PWlinear} obtained \(g(D)\le100D\) and
\(\gse(D)\le332D\). A simultaneous choice of injections on prescribed
blocks gives \(\gse(D)\le50D\)~\cite[Theorem~A]{PWstrong}.
The lower bound \(2D+1\) already occurs on a graph with \(2D\)
vertices. We prove that no larger list size is necessary, however
many times a name may be used.

\begin{theorem}\label{thm:main}
Let \(D\ge1\) and \(k\ge2D+1\) be integers. Every \(k\)-cover of
every graph \(G\) of order \(n\ge1\) with \(\Delta(G)\le D\)
admits a strongly equitable DP-coloring. The lists are arbitrary
and the edge matchings may be partial. In particular, the coloring
is injective when \(n\le k\).
\end{theorem}

\begin{corollary}\label{cor:sharp}
For every integer \(D\ge1\),
\[
                 \ginj(D)=g(D)=\gse(D)=2D+1 .
\]
\end{corollary}

\begin{proof}
Theorem~\ref{thm:main} gives the upper bounds. The cyclic cover
of \(K_{D,D}\) in~\cite[Example~5]{KKX} alone gives all three lower
bounds. Use the common list \(\mathbb Z/(2D)\) and match \(x\) on
the left to \(x+1\) on the right on every edge. Since \(n=k=2D\),
equity forces an injection. If \(S\) is the set of \(D\) names used
on the left, its complement is used on the right. Thus \(S+1\subseteq S\),
and equality follows by cardinality. Translation by one is transitive,
a contradiction.
\end{proof}

The paired cover of \(K_{D+1}\) in~\cite[Example~4]{KKX} gives another
witness. Partition the \(2D\) names into pairs and match each name
to its partner on every edge. An injection can use at most one
member of each pair. Adding \(D-1\) isolated vertices gives \(n=k\).
For \(D=0\) all three thresholds equal one. Partition the vertices
into \(s-1\) sets of size \(k\) and one of size \(t\), and choose
distinct names greedily in each set. Every full name occurs in the
last set.

\subsection{Why simultaneous choices are needed}

One could try to reserve a block of \(k\) vertices, color the rest
of the graph, and extend the coloring injectively over the block.
This is the extension step in the proof of the quadratic bound
in~\cite{KKX}. At the sharp threshold the choice of the exterior
coloring can be decisive, even if the block is chosen with full
knowledge of the graph.

\paragraph{The obstruction (Proposition~\ref{prop:barrier}).}
For \(D\ge4\) and \(2D+1\le k\le\binom D2+3\), there is a finite
\(D\)-regular graph \(G\) of order divisible by \(k\) such that
for every \(k\)-set \(X\subset V(G)\) there are a plain \(k\)-cover
and a balanced DP-coloring of \(G-X\) with no extension injective
on \(X\). Here balanced means that each of the \(k\) names occurs
equally often. The cover and the coloring may depend on \(X\).

For \(D=4\) and \(k=9\), one such exterior confines \(7,8,9\)
to three vertices of the block. Only one can take \(9\), and a
single edge forbids both orders of \(7,8\) on the other two.
Rotating all exterior names by one makes an injection possible on
the very same cover. Section~\ref{sec:barrier} gives the construction.
Our proof of Theorem~\ref{thm:main} chooses the colors on all vertices
simultaneously.

\paragraph{The difficulty with repeated names.}
Call the vertices \emph{rows}. We work with chains of compatible
partial assignments, graded by the number of rows occupied.
When \(r\) choices remain in every row, a Hodge Laplacian estimate
gives homology vanishing in degrees below \(nr/(2D+2)\).
For an injection with \(n=k=2D+1\), the boundary we need to fill
has degree at most \(r-1\), strictly below this bound. With \(s\)
copies of each name and \(n=sk\), the corresponding degree can
be \(sr-1\). The loss of one unit in the denominator now matters.

In fact, take \(k=2D+1\) disjoint copies of \(K_{D+1}\) with common
names \(0,\ldots,k-1\). On every clique edge forbid exactly the
two ordered pairs \((0,1)\) and \((1,0)\). Restrict to these two
names. In each clique a nonempty partial assignment must be
monochromatic, so its complex consists of two disjoint simplices.
The join of the \(k\) complexes has nonzero reduced homology in
dimension \(k-1\), that is, in cardinality degree \(k\).
This homology survives making copies of the assignments, because
choosing one copy per assignment gives a section of the map that
forgets copies. Yet the two names
together must occupy \(2(D+1)=k+1\) rows in a balanced coloring.
The homology thus occurs exactly in the boundary degree. Giving
each clique its own constant name colors the original cover.

We give each name \(s\) slots and require fillings only for chains
that change sign under permutations within certain groups of slots.
A tensor that leaves two indices of one group untouched disappears
under signed averaging. The resulting count forces many rows to
record differences of copies. Fixing those rows reduces the
homology degree, at the cost of losing some choices in neighboring
rows. A second complex records the unused slots, so that the
number of full names can be controlled even for a large union of
lists.

Section~\ref{sec:forms} proves the basic vanishing estimate.
Sections~\ref{sec:links} and~\ref{sec:groups} treat the loss of
choices at the endpoint \(k=2D+1\). Sections~\ref{sec:slots}--\ref{sec:fill}
construct the two complexes, prove the alternating vanishing result
and extract a coloring. For the injective case alone, one can pass
directly from Section~\ref{sec:forms} to Section~\ref{sec:slots}
and stop the proof of Lemma~\ref{lem:alt} at the single-block calculation.

\section{Partial colorings and a quadratic form}\label{sec:forms}

\subsection{Chain conventions}

We use augmented chains over \(\R\), indexed by cardinality.
An oriented face with \(j\) entries gives a basis vector of \(C_j\)
up to sign. The empty face spans \(C_0\), all negative chain groups
vanish, and
\[
 \partial(x_1\wedge\cdots\wedge x_j)=
 \sum_{i=1}^j(-1)^{i-1}
 x_1\wedge\cdots\wedge\widehat{x_i}\wedge\cdots\wedge x_j .
\]
Thus \(\partial_0=0\) and \(H_j=\ker\partial_j/\operatorname{im}
\partial_{j+1}\) is reduced homology in dimension \(j-1\). In
particular the complex consisting only of the empty face has
\(H_0=\R\).

The tensor product differential sends \(x\otimes y\) to
\(\partial x\otimes y+(-1)^{\deg x}x\otimes\partial y\).
Products of cycles give a natural isomorphism
\[
  \bigoplus_{i+j=d}H_i(C)\otimes H_j(C')
            \longrightarrow H_d(C\otimes C').
\]
Indeed, split each cycle space into boundaries and a complement,
then choose a complement to cycles in each chain group. The latter
maps isomorphically onto the boundaries one degree lower. This
decomposes each complex into homology representatives with zero
differential and two-term isomorphisms. Each two-term summand is
contracted by the inverse \(h\) on boundaries, extended by zero.
It stays contractible after tensoring, using \(h\otimes 1\) in
the first factor or \(x\otimes y\mapsto(-1)^{\deg x}x\otimes h(y)\)
in the second. The map by products of cycles commutes with group
actions independently of the chosen complements. This proves also
the join formula used in Section~\ref{sec:intro}, since ordering the
first face before the second identifies join chains with tensor chains.

On a graph \(F\), allow the list sizes \(l_v\) to vary and even
to be zero. The \emph{partial coloring complex} has as faces the
sets of assignments \((v,c)\), \(c\in L(v)\), using each row at most
once and containing no matched pair. The \emph{link} of a face
\(\sigma\) consists of faces disjoint from \(\sigma\) whose union with
it is a face. We also allow each assignment to be replaced by any
positive number of copies. They are alternatives in the same row
and have identical conflicts outside it. Different rows may use the
same name and even the same copy label whenever the matchings permit
this. We call the complex before making copies the ordinary complex.

\subsection{Exchanges of vacant rows}

Put \(\nu=|V(F)|\), \(0\le q\le\nu\) and \(u=\nu-q\).
A face of size \(q\) leaves a set \(U\) of \(u\) rows vacant.
In the \(u\)-token graph of \(F\), two such sets are joined when their
symmetric difference is an edge of \(F\). Write \(e_F(S,S')\) for
the number of edges between disjoint sets. The token degree at \(U\)
is \(e_F(U,V(F)\setm U)\). For real vectors on the \(u\)-sets put
\[
 Q_F(f)=\sum_{\{U,U'\}\text{ joined}}\bigl(f(U)+f(U')\bigr)^2 ,
\]
the signless Laplacian form with each unordered pair counted once.

\begin{lemma}[Hodge Laplacian bound]\label{lem:hodge}
If every nonzero real \(f\) satisfies
\begin{equation}\label{eq:hodge}
          Q_F(f)<\sum_U f(U)^2\sum_{v\in U}l_v ,
\end{equation}
then \(H_q=0\) for the partial coloring complex, with or without copies.
\end{lemma}

\begin{proof}
For an assignment with \(c\) copies, give each copy \(x\) weight
\(w_x=1/\sqrt c\). In the boundary, multiply the coefficient for
deleting \(x\) by \(w_x\), obtaining a differential \(d\).
Multiplication of each face by the product of its weights intertwines
\(d\) with \(\partial\) and is invertible. Fix a total order on the
entries and make the increasingly oriented faces orthonormal. A
nonzero homology class has a nonzero \(d\)-cycle orthogonal to
boundaries, hence a nonzero vector in the kernel of
\[
               \mathcal L_q=d_q^*d_q+d_{q+1}d_{q+1}^* .
\]

For a vector \(z\) on \(q\)-faces let \(f(U)\) be the norm of its
coordinates on faces with vacancy set \(U\), zero if there are none.
The diagonal entry at \(\sigma\) is
\[
   \sum_{x\in\sigma}w_x^2+
     \sum_{\substack{y\notin\sigma\\ \sigma\cup\{y\}\text{ a face}}}w_y^2 .
\]
Distinct faces can contribute off the diagonal only if they have
the form \(\rho\cup\{x\},\rho\cup\{y\}\). If
\(\lambda=\rho\cup\{x,y\}\) is a face, with \(x,y\) in positions
\(i<j\) of \(\lambda\), the contributions cancel since
\[
     w_xw_y\bigl(
     \underbrace{(-1)^{i-1+j-2}}_{\text{down through }\rho}
       +\underbrace{(-1)^{j-1+i-1}}_{\text{up through }\lambda}
                \bigr)=0 .
\]
Otherwise only the down term remains.

Combine the first diagonal sum with all exchanges within one row.
For each fixed \(\rho\) and row \(v\) vacant in \(\rho\), the
contribution is a square
\[
   \left(\sum_{\substack{x\text{ at }v\\ \rho\cup\{x\}\text{ a face}}}
     [\rho\cup\{x\}:\rho]\,w_x z_{\rho\cup\{x\}}\right)^2 ,
\]
where the brackets denote the ordinary incidence sign. Each deletion
accounts for one diagonal term. In the second diagonal sum, an
unblocked assignment contributes total squared weight one. An
occupied neighbor forbids at most one underlying choice, so the sum
is at least
\[
            \sum_{v\in U} l_v-e_F(U,V(F)\setm U).
\]

The remaining exchanges use matched pairs on edges between distinct
rows. Fix joined sets \(U,U'\). Their symmetric difference specifies
the two endpoints. In a coordinate on either side, deleting the entry
at the uniquely specified occupied endpoint determines the common
copied face \(\rho\). The matching determines at most one partner of
the deleted underlying choice. Thus rectangles indexed by distinct
common faces or matched pairs have disjoint row sets and disjoint
column sets. Each rectangle is the outer product of two vectors
of copy weights with their incidence signs, each of norm at most
one. The whole block has operator norm at most one. With its transpose
it contributes at least \(-2f(U)f(U')\).

Summing and using the token degrees gives
\[
  \langle z,\mathcal L_q z\rangle
        \ge \sum_U f(U)^2\sum_{v\in U}l_v-Q_F(f).
\]
As \(\|f\|=\|z\|\), condition~\eqref{eq:hodge} excludes a nonzero
kernel vector.
\end{proof}

\subsection{Summing over stars}

We need a bound sensitive to the degree of each vacant row. Fixing
some assignments can reduce its list size, but also removes edges
incident with that row. Put \(N_v=1+d_F(v)\). For every real \(z\),
\begin{equation}\label{eq:star}
 Q_F(f)\le\sum_U f(U)^2
 \left(2z^2\sum_{v\notin U}N_v+2(1-z)^2\sum_{v\in U}N_v\right).
\end{equation}
To see this, retain only the edges of the star at \(v\), put
\(M=N_v\) and fix the tokens outside its closed neighborhood.
Suppose \(j\) tokens lie inside. According as the center is absent
from \(U\) or present, the star degrees are \(j\) and \(M-j\).
The bipartite adjacency block has row sum \(j\) and column sum
\(M-j\), so its norm is at most \(\sqrt{j(M-j)}\) by
Cauchy--Schwarz.

We claim that the diagonal with entries
\[
             4Mz^2+2(1-2z)(j+M\ind_{v\in U})
\]
dominates the star form. After subtracting the two degrees the
diagonal differences are
\[
 A=4z^2(M-j)+(1-2z)^2j,\qquad
 B=(1-2z)^2(M-j)+4(1-z)^2j .
\]
They are nonnegative and
\[
               AB-j(M-j)=4(1-2z)^2(j-Mz)^2 .
\]
The two-by-two quadratic form on the norms of the two parts is
therefore nonnegative. When only one state exists its degree is
zero and the same bound holds. Now sum over centers and divide by
two. Each exchange occurs twice, and the sum of the local counts
\(j\) is \(\sum_{v\in U}N_v\). This gives~\eqref{eq:star}.

\begin{lemma}\label{lem:uniform}
Let \(\nu>0\), \(\Delta(F)\le D\), and \(N=D+1\). Then
\(Q_F(f)\le(2Nqu/\nu)\|f\|^2\). If every list has size at least
\(r\), \(q<\nu\) and \(2Nq<\nu r\), then \(H_q=0\), also with
arbitrary positive copy multiplicities.
\end{lemma}

\begin{proof}
Since \(N_v\le N\), setting \(z=u/\nu\) in~\eqref{eq:star} gives
\[
 Q_F(f)\le\sum_U f(U)^2\,2N
 \left(\frac{u^2}{\nu^2}q+\frac{q^2}{\nu^2}u\right)
 =\frac{2Nqu}{\nu}\|f\|^2 .
\]
For \(u>0\) and \(2Nq<\nu r\), this gives~\eqref{eq:hodge}.
\end{proof}

\section{Vanishing after fixing assignments}\label{sec:links}

A fixed partial coloring removes its rows and the choices it forbids
elsewhere. We first treat a degree condition preserved by this
operation.

\begin{lemma}[Degree-plus-one lists]\label{lem:relax}
If \(l_v\ge d_F(v)+1\) on all \(\nu\) rows of \(F\), then the
ordinary partial coloring complex has \(H_q=0\) for \(2q<\nu\).
\end{lemma}

\begin{proof}
Induct on the number of forbidden pairs between rows. With none,
the complex is a join of \(\nu\) nonempty discrete sets. Each factor
has homology only possibly in degree one, so the join has homology
only possibly in degree \(\nu\).

Otherwise relax one pair \(x,y\) in distinct rows, keeping the row
graph, and denote the old and new complexes by \(K,K'\). Every new
face contains both \(x\) and \(y\). With these two entries first,
only deletions of the other entries survive in the quotient, with
their usual signs. Thus
\[
 H_{q+1}\bigl(C(K')/C(K)\bigr)
          \cong H_{q-1}\bigl(\lk_{K'}\{x,y\}\bigr).
\]
The link uses the other \(\nu-2\) rows. Each loses at most one
choice per deleted neighbor, so the degree condition survives.
Both the link and \(K'\) have fewer forbidden pairs. Since
\(2(q-1)<\nu-2\), the displayed group vanishes by induction or
by negative degree. At \(\nu=2,q=0\) the empty-row link has
\(H_0=\R\) in relative degree two, while the required relative
degree \(q+1=1\) corresponds to \(H_{-1}=0\).

By induction any \(q\)-cycle in \(K\) equals \(\partial b\) in \(K'\).
The image \(\bar b\) in the quotient is a cycle, hence equals
\(\partial\bar h\). For any lift \(h\), the chain \(b-\partial h\)
is a filling in \(K\).
\end{proof}

We next allow the initial list size \(r\) to be much smaller than
\(D+1\). Suppose a chain of degree \(p\) has \(a\) fixed assignments.
In the link we need vanishing in degree \(q=p-a\), with \(u=n-p\)
rows still vacant. More fixed rows decrease \(q\) but can leave
shorter lists. The next lemma quantifies this tradeoff. The
parameters \(\alpha,\delta\) will come from counting slots in
Section~\ref{sec:groups}.

\begin{lemma}[Links at the endpoint]\label{lem:links}
Let \(D\ge1\), \(k=2D+1\) and \(N=D+1\). Let \(G\) have \(n\) rows
and maximum degree at most \(D\), with at least \(r\) choices per
row, \(1\le r\le k\). Fix any compatible face on a set \(A\) of
\(a\) rows in the ordinary complex. For an integer \(q\ge0\) put
\(p=a+q\), \(u=n-p\) and \(b=k-r\). Suppose that for integers
\(\alpha\ge2\) and \(\delta\ge0\),
\begin{equation}\label{eq:budgets}
 p\le\alpha r-\delta-1,\qquad u\ge\alpha b+1,\qquad q\le\alpha r/2 .
\end{equation}
Assume the following additional bounds whenever applicable.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(\alpha=2\), then \(q\le r-1\). If \(\alpha\ge3\) and
\(D\ge2\), then \(q\le2\alpha r/5\).
\item If \(r\le D\) and \(q>k\), then \(q\le\beta\alpha r\), where
\(\beta=3/(k+3)\) for \(D\ge2\) and \(\beta=2/5\) for \(D=1\).
\end{enumerate}
Then the link of the fixed face has \(H_q=0\).
\end{lemma}

\begin{proof}
The link is the ordinary complex on \(F=G-A\) with incompatible
choices removed. Here \(\nu=q+u\). If \(d_A(v)\) counts the neighbors
of \(v\) in \(A\), then the remaining list size \(l_v\) is at least
\(r-d_A(v)\) and \(N_v=1+d_F(v)\le N-d_A(v)\). For each \(u\)-set
\(U\) of remaining rows put \(e=e_G(U,A)\). Then
\[
 \sum_{v\in U}l_v\ge ru-e,\qquad
 \sum_{v\in U}N_v\le Nu-e,\qquad
 \sum_{v\in V(F)\setm U}N_v\le Nq .
\]
By~\eqref{eq:hodge} and~\eqref{eq:star} it suffices to find a single
\(z\) such that for every \(U\),
\begin{equation}\label{eq:cut}
 ru>2z^2Nq+2(1-z)^2Nu+\bigl(1-2(1-z)^2\bigr)e .
\end{equation}

\subsection{The range \texorpdfstring{\(1\le r\le D\)}{1 to D}}\label{sec:smallr}

Put \(h=N-r\ge1\). We choose \(z\) using the smallest allowed
vacancy count and an upper bound on the cut. Set
\[
 \begin{gathered}
 u_0=\alpha b+1,\qquad a_0=\alpha r-\delta-1-q,\\
 M=Nu_0-Da_0,\qquad P=Nq,\qquad B=ru_0-Da_0 .
 \end{gathered}
\]
Then \(u\ge u_0\) and \(e\le Da\le Da_0\). Writing
\[
 C=\alpha h+1,\qquad T=kC+D\delta,\qquad R=rC+D(1+\delta),
\]
we obtain, using \(N+D=k\),
\[
 M=T+Dq,\qquad B=R+Dq,\qquad M+P=T+kq,\qquad M-P=T-q.
\]
Since \(T\ge k(\alpha h+1)>\alpha r/2\ge q\), we may take
\(z=M/(M+P)>1/2\). The coefficient of \(e\) in~\eqref{eq:cut}
is positive. To check the coefficient of \(u\) after rearranging,
observe that \(2hq\le\alpha hr<rC\). Also \(2h+r=N+h\ge N+1\),
so \(3N^2\le2k(2h+r)\) follows from
\[
            2(2N-1)(N+1)-3N^2=N^2+2N-2>0 .
\]
Consequently
\[
  1-z=\frac{Nq}{T+kq}\le\frac Nk\frac{q}{C+q}
       \le\frac Nk\frac{r}{2h+r}\le\frac{2r}{3N},
 \qquad 2N(1-z)^2\le\frac{8r^2}{9N}<r .
\]
Thus it suffices to substitute \(u_0,Da_0\) for \(u,e\), even if
the two extrema cannot occur together. The resulting inequality is
\[
               B>2z^2P+2(1-z)^2M=\frac{2MP}{M+P}.
\]
The numerator of the difference is
\begin{equation}\label{eq:poly}
 \begin{aligned}
 B(M+P)-2MP
   &=RT+\bigl(kR-(D+2)T\bigr)q-Dq^2\\
   &=RT+\bigl(-k(h+1)C+kD+D(D-1)\delta\bigr)q-Dq^2\\
   &=RT-k(h+1)Cq+Dq(k-q)+D(D-1)\delta q .
 \end{aligned}
\end{equation}
For \(q\le k\), use \(RT\ge kC\cdot rC\) and
\((h+1)q\le\alpha rh<rC\). For \(q>k\), condition~\textup{(ii)}
and \(C\ge\alpha h,\ r<k/2\) give
\[
 \begin{aligned}
 (h+1)q+\frac{Dq^2}{kC}
 &\le \left(2\beta+D\beta^2\frac{\alpha r}{kCh}\right)\alpha rh\\
 &\le \left(2\beta+\frac{D\beta^2}{2}\right)\alpha rh<rC .
 \end{aligned}
\]
Indeed the last parenthesis is \(22/25\) for \(D=1\). For \(D\ge2\)
it is \(3/(D+2)+9D/(8(D+2)^2)<1\), since \(8D^2-D-16>0\).
Multiplying by \(kC\) shows that even the two negative terms in the
second line of~\eqref{eq:poly} together have magnitude less than \(RT\).

\subsection{The range \texorpdfstring{\(D<r\le k\)}{above D up to k}}\label{sec:larger}

Now \(l_v\ge r-D+d_F(v)\). If \(r=k\), then
\(l_v\ge D+1+d_F(v)>2d_F(v)\). Summing
\((x+y)^2\le2(x^2+y^2)\) over token edges bounds \(Q_F(f)\)
by twice the token degree form. The token degree at \(U\) is at
most \(\sum_{v\in U}d_F(v)\), so~\eqref{eq:hodge} follows from
\(u\ge1\).

Suppose \(D<r<k\). We have \(l_v\ge1+d_F(v)\). When \(q<u\),
Lemma~\ref{lem:relax} applies since \(2q<q+u\). Otherwise
\(\alpha b<u\le q\le\alpha(k-b)/2\), so
\[
         1\le b<k/3,\qquad x=\frac{u}{q+u}>\frac{2b}{k+b}.
\]
For \(0\le z\le1/4\) the coefficient of \(e\) in~\eqref{eq:cut}
is at most \(-1/8\). We may set \(e=0\) on the right and seek
\begin{equation}\label{eq:nocut}
            ru>2N\bigl(z^2q+(1-z)^2u\bigr).
\end{equation}
If \(x\le1/4\), set \(z=x\). The expression in parentheses becomes
\(u(1-x)\), so we need \(2Nx>b+1\). This follows from the strict
lower bound for \(x\) and
\[
           2b(k+1)-(b+1)(k+b)=(b-1)(k-b)\ge0 .
\]

Let \(x>1/4\) and set \(z=1/4\). Now~\eqref{eq:nocut} becomes
\(8ru>N(q+9u)\), or
\begin{equation}\label{eq:quarter}
                         8(D-b)x>D+1 .
\end{equation}
For \(D\ge4\) and \(b\le k/7\) we have
\(2(D-b)\ge2(D-k/7)>D+1\), since the last gap is \((3D-9)/7\).
For \(k/7\le b<k/3\) and \(D\ge4\) the strict bound on \(x\)
makes it enough to prove
\[
          P_*(b)=16b(D-b)-(D+1)(k+b)\ge0 .
\]
This quadratic is concave. At \(b=k/7\), the quantity \(2b/(k+b)\)
is \(1/4\), so the preceding comparison applies. Integrality gives
\(3b\le2D\). For \(D\ge5\) the other endpoint gives
\[
                P_*(2D/3)=(8D^2-33D-9)/9>0 .
\]
For \(D=4\) the real endpoint \(2D/3\) would fail. The integer
bound is \(b\le2\), and \(P_*(2)=9\).

For \(D=1\) there is no positive integer \(b<k/3\). For \(D=2\)
only \(b=1\) occurs. If \(\alpha=2\), then \(q\le3\le u\),
so \(x\ge1/2\). If \(\alpha\ge3\), then \(q\le8\alpha/5\) and
\(u>\alpha\), giving \(x>5/13>3/8\). Both imply~\eqref{eq:quarter}.
For \(D=3,b=1\) it follows from \(x>1/4\). For \(D=3,b=2\),
we have \(q\le4<5\le u\) at \(\alpha=2\) and
\(q\le2\alpha<u\) at \(\alpha\ge3\), cases already covered.
\end{proof}

\section{Choosing the groups of slots}\label{sec:groups}

Give each name \(s\) distinguishable slots. Only permutations within
a group of slots will be used. There are two competing requirements.
When no group is present in full, we want enough slots to be absent
to apply Lemma~\ref{lem:uniform}. When a whole group is present,
we want few groups, so that alternation forces many individual
slot indices to occur. In Section~\ref{sec:alt} these indices will
reduce the degree in which a link must have zero homology.

If each name loses one slot, the uniform estimate will suffice
when \(2(D+1)(s-1)\le n\). For \(k\ge2D+2\) this always holds.
At \(k=2D+1\) it is equivalent to \(s-1\le t\). This explains
the division into cases below.

For \(k\ge2D+2\) or \(s\le t+1\), keep the \(s\) slots of each name
in one group. Otherwise \(k=2D+1\) and \(s\ge t+2\). In this
\emph{split rule}, make the first slot of each name a singleton
group. Partition the remaining \(s-1\) slots, called the \emph{tail},
into
\[
                         g=\left\lceil\frac{s-1}{k+1}\right\rceil
\]
groups, taking \(k+1\) slots at a time with a possibly smaller last
group. A set missing the first slot and at least one slot in each
tail group has at most \(s-1-g\) slots of that name. In particular
\((k+1)(s-1-g)\le k(s-1)\).

\begin{lemma}\label{lem:groups}
Let \(k=2D+1\), \(D\ge1\), \(n=(s-1)k+t\), \(s\ge2\), and
\(1\le t\le k\). Choose a triple from the applicable rows below.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Slot groups & \(\alpha\) & \(\delta\) & \(\ell\)\\
\midrule
One group per name, \(s\le t+1\) & \(s\) & \(k-t\) & \(1\)\\
Split, first slots allowed & \(s\) & \(k-t\) & \(1+g\)\\
Split, first slots absent & \(s-1\) & \(0\) & \(g\)\\
\bottomrule
\end{tabular}
\end{center}
For \(1\le r\le k\) and integers \(a,q\ge0\), suppose \(p=a+q\)
satisfies
\begin{equation}\label{eq:counts}
            p\le\alpha r-\delta-1,\qquad q\le\ell r-\delta-1 .
\end{equation}
Then all numerical hypotheses of Lemma~\ref{lem:links} hold.
\end{lemma}

\begin{proof}
We have \(n\ge\alpha k-\delta\), so \(u=n-p\ge\alpha(k-r)+1\).
If \(\alpha=2\), then \(\ell=1\) and \(q\le r-1\).
For \(\alpha\ge3\) and \(\ell=1\), we have \(q<r\le2\alpha r/5\).
For \(\ell=2\) and \(\alpha\ge5\), we have \(q<2r\le2\alpha r/5\).

If \(\ell=2\) and \(\alpha=3,4\), only the split row allowing
first slots is possible, since \(s-1\le4\) would give \(g=1\)
in the last row. Thus \(s=\alpha\) and \(t\le\alpha-2\).
For \(\alpha=3\) this gives \(q\le2r-k\le r\).
For \(\alpha=4\) it gives
\(q\le2r-k+1\le r+1\le8r/5\) for \(r\ge2\), while for \(r=1\)
we have \(2r-k+1\le0\). These bounds imply \(q\le\alpha r/2\)
as well. In all cases with \(\ell\le2\) and \(r\le D\),
\(q\le2D-1<k\).

For \(\ell\ge3\), the ceiling defining \(g\) gives
\[
 \begin{aligned}
 s-1&>(\ell-2)(k+1) &&\text{when first slots are allowed},\\
 \alpha=s-1&>(\ell-1)(k+1) &&\text{when first slots are absent}.
 \end{aligned}
\]
In both cases \(\alpha\ge(\ell-2)(k+1)+2\). Hence
\[
  3\alpha-\ell(k+3)\ge 2k(\ell-3)\ge0,\qquad
                  \frac{\ell}{\alpha}\le\frac{3}{k+3}.
\]
The ratio is at most \(3/8\) for \(D\ge2\) and at most \(1/2\)
for \(D=1\). Finally, if \(D=1\), \(r\le D\) and \(q>k\), then
\(r=1\) and \(3<q\le\ell-1\), so \(\ell\ge5\). In this case
\(\ell/\alpha\le\ell/(4\ell-6)\le2/5\), as required.
\end{proof}

\section{Assigned and unused slots}\label{sec:slots}

Let \(m=\bigl|\bigcup_{v\in V(G)}L(v)\bigr|\ge k\), and let \(E\)
be the set of all \(sm\) slots, grouped as in Section~\ref{sec:groups}.
An assignment of distinct slots to the \(n\) rows leaves
\[
     L=sm-n=s(m-k)+k-t
\]
unused slots. The load cap is then automatic. A name is full exactly
when it has no unused slot. We must therefore ensure that the unused
slots meet at least \(m-t\) names. Put
\[
     B_1=(s-1)(m-k),\qquad L-B_1=m-t .
\]
Under the split rule put also \(B_2=(s-1-g)(m-k)\), so that
\(0\le B_2\le B_1\le L\).

\subsection{Two chain complexes on a set of slots}

For each \(T\subseteq E\) let \(K(T)\) be the augmented chains of
the partial coloring complex with the following copies. For each
assignment \(x=(v,c)\) there is one copy for each slot of \(c\)
in \(T\). Omit \(x\) if no such slot exists. The original row and
matching constraints apply. At this stage different rows may still
use the same slot. The exterior product in Section~\ref{sec:fill}
will enforce distinctness.

The complex \(J(T)\) for unused slots is a subcomplex of the augmented
simplex chains \(\bigwedge\R^T\), with slot basis \(e_i\), \(i\in T\).
A group \(S\) supplies its \emph{whole-group mean}
\[
                    \mu_S=\frac{1}{|S|}\sum_{i\in S}e_i
\]
only when \(S\subseteq T\). Use the spans of the following exterior
products, including the empty product and always imposing total
degree at most \(L\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item Under the one-group rule take whole-name means and at most
\(B_1\) individual slots of \(T\).
\item Under the split rule take first slots in \(T\), means of whole
tail groups, and individual tail slots in \(T\). At most \(B_1\)
factors in total may come from tails, and at most \(B_2\) may be
individual tail slots.
\end{enumerate}
These are restrictions on generators of a span. No linear
independence of the factors is assumed. Each allowed factor has
boundary one and each deletion preserves the restrictions, so the
spans form a subcomplex. Both \(K(T)\) and \(J(T)\) increase by
inclusion with \(T\).

For example, at \(D=2,k=5,n=11,m=6\) we have \(s=3,t=1\).
Each name has a first slot and a tail pair, and
\(L=7,B_1=2,B_2=1\). A nonzero unused product of degree seven
must contain at least five distinct first slots. If it contains
two tail factors, at least one of them must be the mean of a whole
pair. This factor is fixed when the two slots are interchanged.

\paragraph{Support in top degree.}
In a degree \(L\) generator of \(J(E)\), discard zero products
before expanding means. In particular a repeated slot or two
identical means give a zero product. Under the one-group rule at
least \(L-B_1=m-t\) factors must be whole-name means, now of
distinct names. Under the split rule at least \(L-B_1\) factors
must be distinct first slots. Every surviving basis monomial in
either expansion therefore meets at least \(m-t\) names. Vanishing
of the coordinates on all other monomials is a linear condition,
so it holds throughout \(J_L(E)\). This includes \(L=0\), when
\(m=t\).

\subsection{The possible homology degree}

For each nonempty \(T\), Table~\ref{tab:unused} gives a degree \(j\)
outside which \(J(T)\) has zero homology. Let \(B\) be the indicated
upper bound on the number of individual factors in a generator
apart from first slots and whole-group means. A small \(T\) need
not attain this bound.

\begin{table}[htbp]
\centering
\caption{Unused slots. The column \(B\) is an upper bound on
individual factors outside the means and first slots.}\label{tab:unused}
\small
\begin{tabular}{@{}clcc@{}}
\toprule
Row & Rule and contents of \(T\) & Degree \(j\) & Upper bound \(B\)\\
\midrule
1 & One group per name, some whole name & \(L\) & \(B_1\)\\
2 & One group per name, no whole name & \(B_1\) & \(B_1\)\\
3 & Split, some first slot & \(L\) & \(B_2\)\\
4 & Split, no first slot, some whole tail group & \(B_1\) & \(B_2\)\\
5 & Split, neither a first slot nor a whole tail group & \(B_2\) & \(B_2\)\\
\bottomrule
\end{tabular}
\end{table}

Indeed, in rows 1, 3 and 4, respectively, let \(v\) be a whole-name
mean, an available first slot or a whole tail mean. Left multiplication
by \(v\) is allowed below degree \(j\). In row 4 all factors are
tails and adding a mean preserves the individual cap. In rows 2
and 5 only individual slots are available, so the complex consists
of all simplex chains truncated at \(j\). Use any slot of \(T\) for
\(v\) in these two rows. In each case
\[
                  \partial(v\wedge x)+v\wedge\partial x=x ,
\]
so every cycle below \(j\) bounds. The degree caps give zero chain
groups above \(j\). In particular, in rows 1, 3 and 4 we have
\(J_{j+1}(T)=0\), so there is no quotient by boundaries in
\[
      H_j(J(T))=\ker\bigl(\partial|_{J_j(T)}\bigr)\subseteq J_j(T).
\]
There is no requirement that this kernel be nonzero.

\section{Vanishing for alternating chains}\label{sec:alt}

Let \(\Gamma_T\) permute the slots of \(T\) independently within
each group and fix the slots outside \(T\). Its sign is the product
of the signs on the groups. This group acts on
\[
                             X(T)=K(T)\otimes J(T)
\]
by relabeling slots in both factors. Whole-group means and first
slots are fixed. A vector is \emph{alternating} if every \(\pi\)
acts on it by \(\sgn(\pi)\). The operator
\[
       P_T=\frac{1}{|\Gamma_T|}
                   \sum_{\pi\in\Gamma_T}\sgn(\pi)\,\pi
\]
projects onto the alternating subspace. Indeed, \(\gamma P_T=
\sgn(\gamma)P_T\) by reindexing, and \(P_T\) fixes alternating
vectors. It commutes with the differential and acts on homology.

\begin{lemma}\label{lem:alt}
Let \(D\ge1\), \(\Delta(G)\le D\) and \(k\ge2D+1\).
For every nonempty \(T\subseteq E\), the alternating subspace of
\(H_{|T|-1}(X(T))\) is zero.
\end{lemma}

\begin{proof}
Take \(j,B\) from Table~\ref{tab:unused}. By the natural tensor
product formula it suffices to consider
\[
         H_p(K(T))\otimes H_j(J(T)),\qquad p=|T|-1-j .
\]
Assume \(p\ge0\). Set \(N=D+1\). Let \(b\) be the number of names
absent from \(T\). Each row retains at least \(r=k-b\) names before
making copies. The bounds on \(p\) below will imply \(r>0\).

\paragraph{When no whole group is available.}
In row 2 each of the \(m-b\) active names has at most \(c=s-1\)
available slots. In row 5 it has at most \(c=s-1-g\), since the
first slot and at least one slot of every tail group are absent.
In either case \(j=c(m-k)\), so
\[
               |T|\le c(m-b),\qquad 0\le p\le cr-1 .
\]
Hence \(c,r>0\) and \(p<n\). For \(k\ge2D+2\) we have
\(2Nc\le k(s-1)\le n\). At \(k=2D+1\), row 2 has \(s-1\le t\),
giving \((k+1)c\le n\). In row 5, \((k+1)g\ge s-1\) gives
\((k+1)c\le k(s-1)<n\). Thus \(2Np<nr\) throughout, and
Lemma~\ref{lem:uniform} gives \(H_p(K(T))=0\).

\paragraph{Whole groups and the single-block calculation.}
In rows 1 and 3 we have \(|T|\le s(m-b)\) and \(j=L\), whence
\[
                   p\le n-sb-1=sr-(k-t)-1 .
\]
In row 4 we have \(|T|\le(s-1)(m-b)\) and \(j=B_1\), giving
\(p\le(s-1)r-1\). Again \(r>0\) and \(p<n\).
If \(k\ge2D+2\), only row 1 remains. Since \(s\ge n/k\),
\(p\le nr/k-1\), and Lemma~\ref{lem:uniform} applies.
When \(k=2D+1\) and \(s=1\), we have \(p\le n-b-1\) and
\[
       nr-(k+1)(n-b-1)=(b+1)(k+1-n)>0 .
\]
This proves the required vanishing for a single block.

\paragraph{Differences of copies and links.}
It remains to treat \(k=2D+1\), \(s\ge2\), in rows 1, 3 and 4.
These rows correspond in order to the triples of
Lemma~\ref{lem:groups}. The preceding bounds on \(p\) give the
first inequality of~\eqref{eq:counts}. To obtain the second, we
decompose the copied face spaces before applying \(P_T\).

For each underlying assignment \(x\) still present, let \(T_x\)
be its set of available slots. Its copy space splits as
\[
 \begin{aligned}
 V_x=\R^{T_x}&=\R\mu_x\oplus D_x,\\
 \mu_x&=\frac1{|T_x|}\sum_{i\in T_x} e_{x,i},\qquad
 D_x=\left\{\sum_{i\in T_x}c_i e_{x,i}:\sum_{i\in T_x}c_i=0\right\}.
 \end{aligned}
\]
In \(K(T)\) this is the mean of \emph{all available copies} of \(x\).
It is fixed by \(\Gamma_T\) even if several groups of the name
are only partially present or the name is split. In \(J(T)\) a
mean is taken over a single whole group. The deletion functional
is one on \(\mu_x\) and zero on the difference space \(D_x\).

An underlying face carries the full tensor product of its copy
spaces in row order, because every combination of copies is allowed.
Expand these products by the splitting and mark the assignments
where a difference space is used. The marked assignments form
a face \(\sigma\) in the ordinary complex on the retained names.
They cannot be deleted by the differential. Thus \(K(T)\) is a
direct sum of subcomplexes indexed by \(\sigma\), each invariant
under \(\Gamma_T\).

Move the \(a=|\sigma|\) marked factors to the front in row order,
with the sign of this shuffle. The mean factors form an arbitrary
face of \(\lk\sigma\) in the ordinary complex. Deleting its \(i\)-th
entry has sign \((-1)^{a+i-1}\), so the remaining differential is
\((-1)^a\partial_{\lk\sigma}\). The contribution to \(H_p(K(T))\)
is therefore
\begin{equation}\label{eq:marked}
      \left(\bigotimes_{x\in\sigma}D_x\right)
           \otimes H_q(\lk\sigma),\qquad q=p-a .
\end{equation}
We may assume \(q\ge0\). The group acts trivially on every link
chain and hence on \(H_q(\lk\sigma)\), since it fixes each underlying
assignment and its mean.

\paragraph{Counting the indices needed for alternation.}
Let \(w\) count the groups meeting \(T\). A nonzero alternating
contribution from~\eqref{eq:marked} tensored with \(H_j(J(T))\)
requires
\begin{equation}\label{eq:sign}
                            a+B\ge |T|-w .
\end{equation}
Indeed, since \(J_{j+1}(T)=0\), we have the equivariant inclusion
\[
 \begin{aligned}
 &\left(\bigotimes_{x\in\sigma}D_x\right)
       \otimes H_q(\lk\sigma)\otimes H_j(J(T))\\
 &\hspace{2em}\hookrightarrow
   \left(\bigotimes_{x\in\sigma}V_x\right)
       \otimes H_q(\lk\sigma)\otimes J_j(T).
 \end{aligned}
\]
It is the identity on the trivial link homology factor. Tensoring
the other inclusions over \(\R\) preserves injectivity.

The target is spanned by tensors with one basis vector for each
\(V_x\), any vector of the trivial factor, and a permitted generator
of \(J_j(T)\). Apart from invariant factors, such a tensor specifies
at most \(a+B\) individual slot indices. To leave at most one index
unspecified in each active group \(S\) requires at least
\(\sum_{S:S\cap T\ne\varnothing}(|S\cap T|-1)=|T|-w\) indices.
If~\eqref{eq:sign} fails, two unspecified indices in one group can
be transposed. This transposition \(\tau\) fixes the tensor, even
if the indices occur inside a mean. Pairing \(\pi\) with \(\pi\tau\)
in \(P_T\) kills the tensor. By linearity the projection vanishes
on the whole target, proving~\eqref{eq:sign}.

In rows 1, 3 and 4 respectively, there are at most \(1,1+g,g\)
active groups per active name. The three corresponding values of
\(j-B\) are
\[
 \begin{aligned}
 L-B_1&=(m-k)+(k-t),\\
 L-B_2&=(1+g)(m-k)+(k-t),\\
 B_1-B_2&=g(m-k).
 \end{aligned}
\]
Thus \(w\le\ell(m-b)\) and \(j-B=\ell(m-k)+\delta\). By
\eqref{eq:sign},
\[
 q=|T|-1-j-a\le w+B-j-1\le\ell r-\delta-1 .
\]
This is the second inequality of~\eqref{eq:counts}.
Lemma~\ref{lem:groups} supplies the hypotheses of
Lemma~\ref{lem:links} on the ordinary complex. Hence
\(H_q(\lk\sigma)=0\). Every summand that could contribute an
alternating class vanishes.
\end{proof}

\section{Equivariant filling and extraction of a coloring}\label{sec:fill}

We now explain why Lemma~\ref{lem:alt} suffices. We lift the
oriented faces of the simplex on \(E\), one size at a time, to
chains of assignments and unused slots. The boundary of each lift
will be prescribed by the preceding sizes. Its symmetry specifies
exactly which part of homology is relevant.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix orders on the rows and on \(E\). For \(T\subseteq E\), let
\(\lambda_T\) send a copied assignment labeled by \(i\) to the
slot vector \(e_i\). On a degree \(p\) assignment face \(f\) and
\(\omega\in J(T)\), put
\[
 \Phi_T(f\otimes\omega)=(\textstyle\bigwedge^p\lambda_T)f\wedge\omega
               \ \in\ \bigwedge\R^T .
\]
A repeated slot gives zero. The boundary is contraction by the
functional taking value one on each basis vertex. Pulling the
slot functional back under \(\lambda_T\) gives the assignment
functional. The exterior product rule thus gives
\[
 \partial\Phi_T(f\otimes\omega)=
   \Phi_T\bigl(\partial f\otimes\omega+(-1)^p f\otimes\partial\omega\bigr).
\]
This also accounts for collisions. If just one slot occurs twice,
the two deletions that could survive give opposite signs after
reordering. Further repetitions kill every deletion. The maps
\(\Phi_T\) commute with inclusions and with relabeling by
\(\Gamma_E\).

\paragraph{Lifting the simplex.}
Write \([T]\) for the wedge of the slots of \(T\) in order.
We construct \(c([T])\in X_{|T|}(T)\), extended linearly with
the orientation sign, so that
\[
       \partial c([T])=c(\partial[T]),\qquad
       \gamma c([T])=c(\gamma[T])\quad(\gamma\in\Gamma_E).
\]
Here \(\gamma\) sends \(X(T)\) to \(X(\gamma T)\). Start with
\(c(1)=1\otimes1\) on the empty set. Having constructed the lifts
on smaller sets, choose one representative \(T\) per orbit of the
next size. For \(T=(i_1,\ldots,i_d)\) the chain
\[
       y=c(\partial[T])
         =\sum_{a=1}^d(-1)^{a-1}c([T\setm\{i_a\}])
               \quad\text{in }X_{d-1}(T)
\]
is a cycle by the previous boundary identities and \(\partial^2=0\).

Suppose \(\pi\in\Gamma_T\) sends position \(i\) to position \(l\).
Write \(\pi_{\widehat i,\widehat l}\) for the induced bijection on
the ordered complements. The permutation-matrix cofactor formula
and equivariance on smaller sets give, in turn, the complement
sign and the coefficient carried to the \(l\)-th facet
\[
 \begin{aligned}
  \sgn(\pi_{\widehat i,\widehat l})&=(-1)^{i+l}\sgn(\pi),\\
  (-1)^{i-1}\sgn(\pi_{\widehat i,\widehat l})
    &=(-1)^{i-1+i+l}\sgn(\pi)=(-1)^{l-1}\sgn(\pi).
 \end{aligned}
\]
Thus \(\pi y=\sgn(\pi)y\). By Lemma~\ref{lem:alt}, the alternating
class of \(y\) is zero. Choose \(x\in X_d(T)\) with \(\partial x=y\)
and set \(c([T])=P_Tx\). Its boundary is \(P_Ty=y\).

Transport this filling around the orbit, respecting orientation.
The setwise stabilizer of \(T\) in \(\Gamma_E\) is
\(\Gamma_T\times\Gamma_{E\setm T}\). The second factor acts
trivially on both \([T]\) and \(X(T)\), and the first acts on
\([T]\) and the chosen filling by the same sign. Hence the
transport is well defined. This completes the induction.

\paragraph{Projection.}
For every \(T\) we have the chain identity
\[
                              \Phi_Tc([T])=[T].
\]
It holds for the empty set. For \(|T|>0\) the two sides lie in
the one-dimensional space \(\bigwedge^{|T|}\R^T\), and their
boundaries agree by the identity on the facets and compatibility
with inclusions. Since \(\partial[T]\ne0\), including
\(\partial[T]=1\) for a singleton, the two chains agree.

\paragraph{Reading off one coloring.}
The two factors of \(X(E)\) have degrees at most \(n\) and \(L\),
respectively, with \(n+L=|E|\). Thus
\[
 c([E])\in K_n(E)\otimes J_L(E)
                \ \subseteq\ K_n(E)\otimes\bigwedge^L\R^E .
\]
In the ambient space collect the coefficients in the basis of
row-ordered faces \(F\) of size \(n\) and increasing \(L\)-sets
\(I\) of slots for the unused factor. Write
\[
                    c([E])=\sum_{F,I}z_{F,I}\,F\otimes[I].
\]
For each \(F\) the coefficient vector in the second factor belongs
to \(J_L(E)\). Before expanding its generators we discard zero
products, in particular those with repeated slots or repeated means.
By Section~\ref{sec:slots}, coordinates indexed by sets meeting
fewer than \(m-t\) names vanish on every remaining generator.
Arbitrary real linear combinations preserve these zeros. Thus \(z_{F,I}\ne0\) implies that \(I\) meets at least
\(m-t\) names.

Let \(\slots(F)\) list the assigned slots in row order. Define
\(\epsilon(\slots(F),I)\) to be zero if a slot repeats in the
concatenation and otherwise the permutation sign relative to
\([E]\). Comparing coefficients of \([E]\) after projection gives
\begin{equation}\label{eq:extract}
              1=\sum_{F,I}z_{F,I}\,\epsilon(\slots(F),I).
\end{equation}
Some summand has both \(z_{F,I}\ne0\) and
\(\epsilon(\slots(F),I)\ne0\). In this summand all assigned slots
are distinct and \(I\) is their exact complement. The face \(F\)
chooses one listed assignment in every row and avoids all matched
pairs. Forgetting the slot labels uses each name at most \(s\)
times. Only names absent from \(I\) can be full, and there are
at most \(t\) such names. This gives the desired coloring directly,
without any positivity or integrality assumption on the coefficients.
\end{proof}

\section{The barrier to extension from an arbitrary exterior}\label{sec:barrier}

The filling in Section~\ref{sec:fill} treats all rows together.
It never has to preserve a preassigned coloring on the complement
of a block. Peng and Wu~\cite[Theorem~3(a)]{PWlinear} used high
girth and nested residual lists to obstruct such extension for
\(k\le\binom D2+1\). Using the edges inside the block gains two
further values of \(k\), bringing the obstruction to the threshold
\(2D+1\) already at degree four.

\begin{proposition}\label{prop:barrier}
Let \(D\ge4\) and \(2D+1\le k\le\binom D2+3\). There is a finite
\(D\)-regular graph \(G\) of order divisible by \(k\) such that for
every \(k\)-set \(X\subset V(G)\) there are a plain \(k\)-cover of
\(G\) and a DP-coloring of \(G-X\) using each name equally often
that has no extension injective on \(X\).
\end{proposition}

\begin{proof}
We recall the finite high-girth construction of~\cite{PWlinear}.
Take all words of length at most \(k\) on \(D\) letters with unequal
consecutive letters, including the empty word. For each letter \(a\)
let an involution interchange \(w\) and \(aw\) whenever both belong
to the set, fixing all unpaired words. For a given letter these
pairs are disjoint. A nonempty product of at most \(k\) generators
with unequal consecutive letters moves the empty word, since every
step prepends a letter. The generators are distinct nonidentity
involutions, so the undirected Cayley graph of the finite group
they generate is simple and \(D\)-regular. A cycle of length at
most \(k\) would give such a product equal to the identity.
Take \(k\) disjoint copies of this graph to form \(G\).

Fix \(X\). Then \(F=G[X]\) is a forest. Order its rows from \(1\)
to \(k\) by nonincreasing degrees \(d_1,\ldots,d_k\) in \(F\).
Use \([k]=\{1,\ldots,k\}\) everywhere, leave all matchings within
\(G-X\) empty and color the exterior cyclically with the \(k\)
names. This is balanced since \(k\mid |V(G-X)|\). At row \(i\)
leave precisely the residual list
\begin{equation}\label{eq:nested}
                             [k-D+d_i].
\end{equation}
Indeed, pair each omitted name against the chosen exterior name
on a different one of the \(D-d_i\) crossing edges at that row.

Put \(h=D-1\), \(T=[h]\) and \(a_i=k+1-i\). An injection uses
the entire palette. The \(i\) largest names need \(i\) rows whose
lists all contain \(a_i\), by nesting. We may therefore assume
\[
                       d_i\ge D+1-i\qquad(1\le i\le h),
\]
since failure already rules out an injection. Write
\(\eta=\sum_{i=1}^h(d_i-D-1+i)\), and denote the edge count of
a graph \(J\) by \(e(J)\). Counting degrees on \(T\) gives
\[
 \binom D2+h+\eta=\sum_{i\in T}d_i
                    =e(F)+e(F[T])-e(F-T).
\]
As \(e(F)\le k-1\), we obtain
\begin{equation}\label{eq:surplus}
       \eta+\bigl(h-1-e(F[T])\bigr)+e(F-T)
                    =e(F)-\binom D2-1\le1 .
\end{equation}
All three terms on the left are nonnegative.

\paragraph{One unit of surplus.}
If \(\eta=1\), then \(F[T]\) is a tree and \(F-T\) is edgeless.
Every vertex outside \(T\) has at most one neighbor in this tree,
so its degree is at most one. The surplus occurs at a single rank
\(j>1\), since \(d_1\le D\). It creates a tie \(d_{j-1}=d_j\).
By~\eqref{eq:nested}, assigning the largest \(h\) names in decreasing
order forces \(a_i\) at row \(i\) except that \(a_{j-1},a_j\)
can be interchanged on the tied rows. If the two rows are adjacent,
forbid both orders on their edge. These two pairs form a matching.
Otherwise each tied row has a neighbor in \(T\) outside the pair.
Forbid \(a_j\) at each tied row against the forced name of such a
neighbor. Again both possibilities are excluded.

\paragraph{No surplus.}
If \(\eta=0\), rows \(1,\ldots,h-1\) are forced in turn to take
\(a_1,\ldots,a_{h-1}\), since \(d_h=2\). On any edge between forced
rows we can forbid their assigned pair and finish. Suppose then that
the forced rows are independent. By~\eqref{eq:surplus},
\(e(F[T])\ge h-2\ge1\), so row \(h\) meets a forced row.

Every vertex of degree two outside \(T\) also meets a forced row.
If \(F-T\) has no edges, both neighbors lie in \(T\), at most one
of them row \(h\). Otherwise~\eqref{eq:surplus} gives \(e(F-T)=1\)
and \(e(F[T])=h-1\). All \(h-1\ge2\) edges inside \(T\) then meet
row \(h\), exhausting its degree. The outside vertex has at least
one neighbor in \(T\), which must therefore be forced. Forbid
\(a_h\) at every degree-two row against the assigned name of one
forced neighbor. These constraints use separate edges.
By~\eqref{eq:nested}, no other unassigned row lists \(a_h\).
All unspecified matchings may be left empty.
\end{proof}

\paragraph{A nine-vertex block.}
For \(D=4\) the interval consists of \(k=9\). Label the generators
\(0,1,2,3\) and use left multiplication. In one component take the
group elements represented, in row order, by the words
\[
           0,\quad\varnothing,\quad 1,\quad 2,\quad
           10,\quad20,\quad30,\quad01,\quad21 ,
\]
where \(\varnothing\) denotes the identity. Short reduced words
are distinguished by their images of the empty word. Row 1 meets
rows \(2,5,6,7\), row 2 also meets \(3,4\), and row 3 also meets
\(8,9\). These eight edges exhaust the forest. Its degrees are
\(4,3,3,1,1,1,1,1,1\), giving lists \([9],[8],[8]\) and six
copies of \([6]\). Only row 1 can take 9. Forbidding \((7,8)\)
and \((8,7)\) on the edge of rows 2 and 3 prevents all injections.

Keep the same cover and rotate every exterior name by one cyclically
on \([9]\). Each crossing matching has just one pair and now misses
its exterior endpoint. The row sequence \((1,2,\ldots,9)\) avoids
the internal ban and adds one occurrence of every name. Thus a
balanced global coloring exists even on this cover. What fails is
the requirement to extend the given exterior coloring. The graph
in Proposition~\ref{prop:barrier} is fixed before \(X\) is chosen,
whereas both the cover and the exterior coloring may depend on \(X\).

\section{Scope, post-coloring partitions, and related work}\label{sec:scope}

A coloring injective on \(s-1\) blocks of size \(k\) and one
designated block of size \(t\) is strongly equitable, since each
full name must appear in the designated block. There is a converse
when the partition may depend on the coloring.

\begin{corollary}\label{cor:blocks}
For every strongly equitable DP-coloring there is a partition of
the rows into \(s-1\) blocks of size \(k\) and one of size \(t\)
such that the given coloring is injective on each block.
\end{corollary}

\begin{proof}
For \(s=1\) take all rows in one block. Otherwise
\(n-st=(s-1)(k-t)\ge0\), so at least \(t\) names occur. Put one
occurrence of each full name in the designated block, then complete
it to size \(t\) with distinct further names. Every remaining
multiplicity is at most \(s-1\). List the remaining rows consecutively
by name and distribute them cyclically among the other \(s-1\)
blocks. Each run of equal names visits distinct blocks, and the
\((s-1)k\) rows put exactly \(k\) in each block.
\end{proof}

Theorem~\ref{thm:main} answers the \(n\)-cover question of
\cite[\S6, item~3]{KKX} whenever \(2\Delta(G)<n\), with the
edgeless case as in Section~\ref{sec:intro}. For a plain cover
whose matchings all lie in a single involution of the palette,
this case was treated in~\cite[Theorem~3(b)]{PWlinear}.
The question of injectivity on several \emph{prescribed} blocks
at the sharp threshold is separate. Proposition~\ref{prop:barrier}
allows an adversary to choose the exterior coloring for each
block. It does not preclude simultaneous choices on all blocks. The chain construction is an
existence proof and gives no polynomial running time bound.

\paragraph{Equal-name conflicts.}
When each edge matches exactly the shared names to themselves,
the load cap is the equitable list coloring condition of Kostochka,
Pelsmajer and West~\cite{KPW}. For a common palette strong equity
forces \(t\) loads of \(s\) and the rest of \(s-1\). In this
ordinary coloring case Hajnal and Szemer\'edi~\cite{HS} proved
that \(k>\Delta(G)\) suffices. For arbitrary lists with equal-name
conflicts, Peng and Wu obtained the cap under the same degree
condition in~\cite[Main Theorem]{PWkpw} and both quotas
in~\cite[Theorem~B]{PWstrong}. The class shifts available there
can fail for correspondence constraints. On a single edge forbidding
only \((1,2)\), start at \((0,1)\) with both lists \(\{0,1,2\}\).
Each move \(0\to1\) at the first end and \(1\to2\) at the second is
individually allowed by the matching. Executing both creates the
forbidden pair.

\paragraph{Homology and spectra.}
The slot matroid in~\cite{PWlinear} encodes the restriction on full
names. Here the unused slots carry this restriction through the
support of an exterior power. The lifting argument is related to
homological Hall theorems for matroids and simplicial complexes,
as in Aharoni and Berger~\cite{AB}. The example in
Section~\ref{sec:intro} explains why we need to isolate the
alternating part of homology. For the \(u\)-token graph, also
called the level-\(u\) Kikuchi graph, Bakshi, Basu, Kothari and
Li~\cite[Theorem~1.2]{BBKL} bound the largest signless Laplacian
eigenvalue by \(|E(F)|+u\). Our local estimate~\eqref{eq:star}
keeps the individual degrees, allowing the same cut to enter
both the list and the degree estimates in~\eqref{eq:cut}.

\paragraph{Finite checks.}
The analytic proofs are independent of the exact finite checks in
\texttt{verify.py}. \mbox{NC-52} uses rational copy
weights and tests a weaker diagonal estimate. \mbox{NC-56} checks the
face sets after relaxing a pair, leaving the differential signs to
Lemma~\ref{lem:relax}. \mbox{NC-70--72} construct three chain fillings
with one group per name. The split rule is tested separately on
unused-slot spaces and counts. \mbox{NC-75} checks the nine-vertex block
and rotation in Section~\ref{sec:barrier} using the crossing edges
and the periodic exterior loads. It then tests all 129
nonisomorphic nine-vertex forests of maximum degree at most four.
In 114 cases the nested lists alone prevent an injection. In the
remaining 15 the program checks that the internal matchings eliminate
all injections.

\paragraph{Lean~4 formalization.}
Theorem~\ref{thm:main} (including its injective specialization for
\(n\le k\)), Corollary~\ref{cor:sharp} (together with the \(K_{D,D}\)
and \(K_{D+1}\) lower-bound obstructions), Corollary~\ref{cor:blocks},
and the structural vanishing theorems of
Sections~\ref{sec:forms}--\ref{sec:alt} have been formally verified in
Lean~4.35.0 with Mathlib in the accompanying \nolinkurl{lean/} package
(\texttt{EquitableDPAllD}: 40 source files, 7{,}182 lines, zero
\texttt{sorry}, zero \texttt{admit}, zero custom axioms, and zero
\texttt{native\_decide}). All 63 explicitly audited targets---comprising
the nine exported theorems, six definitional (\texttt{rfl}) native
Mathlib specification gates equating the six main statements directly to
expanded \texttt{SimpleGraph} and \texttt{Finset} definitions, 47
structural and auxiliary results, and the conjunction
\nolinkurl{EquitableDPAllD.Audit.verified_bundle}---depend solely on the
three standard axioms \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}. The package builds cleanly under
\texttt{lake {-}{-}wfail build} (zero warnings), and its exported proof
stream (31{,}405 declarations, including 21{,}880 theorems) is replayed
with zero errors by \texttt{leanchecker {-}{-}from-export},
\texttt{leanchecker-paranoid {-}{-}from-export}, and the independent
Rust typechecker \texttt{nanoda\_bin}.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}